\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,margin=.88in,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,booktabs,longtable,array,fancyhdr}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A Lean Verified Derivation of the Free Linearized Dirac Equation from a Two Field C19 Lattice Action},pdfauthor={Greg D. Partin},pdfsubject={Research preprint edition 3.2.0},pdfkeywords={Lean 4, formal verification, lattice Dirac, finite-step packet}}
\newcommand{\C}{\mathbb C}\newcommand{\R}{\mathbb R}\newcommand{\ii}{\mathrm i}
\title{\textbf{A Lean Verified Derivation of the Free Linearized Dirac Equation from a Two Field C19 Lattice Action}}
\author{Greg D. Partin\\\small Emergent Physics Lab, Los Angeles, California, USA\\\small ORCID: \href{https://orcid.org/0009-0004-0327-6528}{0009-0004-0327-6528}}
\date{January 4, 2027\\[0.3em]\small Revised research preprint, credit edition 3.2.1\\\small Owner commit \texttt{2a406513c290e6ce83fcce63166108200585fea6}}
\begin{document}
\maketitle
\begin{abstract}
We present the revised machine-checked derivation of the free linearized Dirac equation from a reciprocal two-field cubic C19 lattice action. The earlier edition declared a kinetic weight 1197 and used a quartic reference action. The present production action instead has equal kinetic weights, a sixth-power substrate-density well and a direct substrate spring. Lean proves the relative weight one is uniquely selected under a common inherited Euclidean cubical metric, and proves exact action and first-variation compatibility with the audited equal-metric reference on the selected transverse family, not full nonlinear equivalence. The finite-periodic Hessian yields two identical second-order channels and a lossless four-complex-coordinate cubical Clifford readout. The positive native rest frequency is 19 (the rest positive-to-negative spectral separation is 38), and the continuum free Dirac generator has an explicit C19 spatial remainder. Version 3.0.0 added a real eight-corner representation with a quaternionic commutant and sphere of compatible complex structures, representation-level spin one-half, covariant free observables and a global oriented-root obstruction. For summably dominated positive-frequency data, exact native and tangent spectral components converge together at bounded times under modewise long-wave refinement. Version 3.1.0 restored and strengthened a finite-step scalar/modal packet error estimate on the actual periodic cubic character basis: only modes with nonzero native or comparison amplitude need satisfy the momentum band, and an explicit moving occupied mode on a 16-cubed torus witnesses nonempty support. Version 3.2.0 adds an independent Weyl-carrier Dirac adjoint, invariant indefinite pairing and contracted-current covariance, complementary chirality projectors, and free differential solution transport by the actual Spin lift and inverse Lorentz map. The unnormalised native Weyl readout has Dirac pairing exactly twice the previously verified native bilinear. These remain conditional free tangent and continuum-carrier results, not a nonlinear electron, interacting particle, general fixed-physical-scale continuum limit or empirical theory.
\end{abstract}
\noindent\textbf{Edition and license.} The November 22, 2026 edition (version 2.0.0; \href{https://doi.org/10.5281/zenodo.24444104}{DOI 10.5281/zenodo.24444104}) December 25, 2026 edition (version 3.0.0; \href{https://doi.org/10.5281/zenodo.25644359}{DOI 10.5281/zenodo.25644359}) and January 2, 2027 edition (version 3.1.0; \href{https://doi.org/10.5281/zenodo.25904863}{DOI 10.5281/zenodo.25904863}) remain accessible, with their prior rights and source snapshots unchanged. The present edition extends that same paper family. This revised manuscript is also licensed \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}; Lean source licenses are separate.
\newpage
\tableofcontents
\newpage
\section{Introduction}
The standard Dirac equation is first order and acts on a four-component complex spinor. Here that structure is recovered as a readout of a specified lower-level reciprocal action, with only two native complex three-component fields at each site. The earlier preprint established a chain from its declared action to a free tangent, phase-space readout and cubical Clifford root. This revision retains that method and claim boundary while updating the production action and certified results.
The route runs from the action, its real-coordinate first variation, the uniform vacuum and simultaneous two-channel Hessian to the lossless first-order readout, Clifford factorization and controlled free Dirac limit. Downstream certificates classify representations, spinors, free observables and spectral convergence. These are mathematical consequences of a specified model, not assertions that the native variables describe nature.
\section{Native lattice framework and reciprocal action}
At site $i$ let $\Psi_i,\chi_i\in\C^3$ and set
\[
 \rho_{\Psi,i}=\|\Psi_i\|^2,\quad \rho_{\chi,i}=\|\chi_i\|^2,\quad
 W_i=\chi_i\wedge\Psi_i.
\]
There is no independently declared spinor, gamma matrix, maintained background or gauge-link variable. The directed C19 neighbor set $N$ has six face displacements of weight two and twelve edge displacements of weight one. The production constants are
\[
 \chi_0=19,\quad\kappa=19,\quad B=\chi_0/\kappa=1.
\]
The real action is
\begin{align}
 U_{\mathrm{loc}}&=\sum_i\left[
 \frac{(\rho_{\chi,i}-361)^6}{4\cdot19^8}
 +\tfrac12\rho_{\chi,i}\rho_{\Psi,i}+\tfrac14\rho_{\Psi,i}^2\right],\\
 U_{\mathrm{area}}&=\sum_{i,n\in N}
 \frac{w_n}{2\cdot361}\|W_{i+n}-W_i\|^2,\\
 U_{\mathrm{spring}}&=\sum_{i,n\in N}
 \frac{w_n}{2}\|\chi_{i+n}-\chi_i\|^2,\\
 T&=\tfrac12\sum_i(\|\dot\Psi_i\|^2+\|\dot\chi_i\|^2),\quad
 L=T-U,\quad U=U_{\mathrm{loc}}+U_{\mathrm{area}}+U_{\mathrm{spring}}.
\end{align}
Both directions of every bond are counted. Exterior coordinates $(01,02,12)$ and cross-product order $(12,-02,01)$ have equal norm. The theorem \path{LeanDirac.substrate_action} certifies the constants, action and nonnegative Hamiltonian. \path{LeanDirac.substrate_action_variation} derives directional variations of all potential contributions before linearization. In real-coordinate notation the two reciprocal equations are
\[
 \ddot\Psi_i=-\nabla_{\R,\Psi_i}U,\qquad \ddot\chi_i=-\nabla_{\R,\chi_i}U .
\]
For $F=(\Psi,\chi)$ the native centered update at time step $d$ is
\[
 F_i^{j+1}=2F_i^j-F_i^{j-1}-d^2\nabla_{\R,F_i}U(F^j).
\]
Both incident bond endpoints enter this variation; no imposed linearized force is introduced.
\subsection{Why the kinetic normalization changed}
Version 2.0.0 declared $\kappa=1/63$, $B=1197$ and explicitly did not derive it. The new proof defines a norm-preserving invertible correspondence between cubical vector and bivector coordinates and relative kinetic metric
\[
 K_B(v,w)=\|v\|^2+B\|w\|^2.
\]
A common cubical rotation preserves this metric for every $B$; rotation alone cannot fix the normalization. Requiring both grades inherit one common Euclidean metric forces the coefficients to agree: testing a nonzero unit bivector gives $B=1$. Together with $B=\chi_0/\kappa$, this implies $\kappa=19$. The declarations \path{cubical_vector_bivector_isometry}, \path{kinetic_metric_classification}, and \path{equal_inherited_metric_forces_B_one} express the precise assumption and consequence. This is conditional metric uniqueness, not an empirical derivation of inertia or a uniqueness theorem for the action. Historical candidates $B=1197,19,1$ have squared radial responses $38/63,38,722$ respectively in the \emph{quartic reference} radial calculation. They do not describe the present sixth-power radial law. The reference radial theorem is retained as a control, not repurposed as a production claim.
\section{Vacuum, full tangent and finite C19 dispersion}
The zero-energy uniform representative is $\Psi_i=0$, $\chi_i=19e_3$, both velocities zero. Nonnegative weights and potential make it a global minimum. Take transverse matter perturbations $\Psi_i=\varepsilon(f_i,g_i,0)$, $\chi_i=19e_3$. The exact potential expansion is
\begin{align}
 U(\varepsilon)&=\varepsilon^2 Q(f,g)+\frac{\varepsilon^4}{4}\sum_i(|f_i|^2+|g_i|^2)^2,\\
 Q(f,g)&=\frac{361}{2}\sum_i(|f_i|^2+|g_i|^2)+\frac12\sum_{i,n\in N}w_n
 (|f_{i+n}-f_i|^2+|g_{i+n}-g_i|^2).
\end{align}
The sixth-power well and direct spring vanish on this family. More strongly the checked statement equates the production and audited equal-metric reference action, directional first variation against arbitrary directions on this family, and finite-periodic tangent quotients. The relevant reference Hessian may be reused without equating full nonlinear actions. The linear substrate response to these transverse perturbations is zero, not a maintained substrate condition in nonlinear evolution.
The theorem \path{periodic_modal_action_hessian} treats both profiles simultaneously. On valid finite-periodic momenta $k$ the exact transport symbol is
\[
 K_{19}(k)=\sum_{n\in N}w_n|1-e^{\ii k\cdot n}|^2.
\]
The first moment vanishes and $\sum_nw_n n_a n_b=12\delta_{ab}$, so that
\[
 K_{19}(k)=12|k|^2+R_{\rm space}(k),\quad |R_{\rm space}(k)|\leq40r^4
\]
if $|k_a|\leq r$ for each coordinate and $0\leq r\leq1/2$. Both transverse scalar modes satisfy
\[
 \ddot f_k=-E_k^2f_k,\quad\ddot g_k=-E_k^2g_k,\quad
 E_k^2=361+K_{19}(k).
\]
The continuum coordinate speed is $c_{19}=\sqrt{12}$ and positive rest frequency $m=\chi_0=19$. Neither is calibrated to physical units. The direct theorem \path{substrate_action_mode_to_free_dirac} ties the first variation, Hessian, native generator, restricted readout uniqueness, and remainder to the zero continuum covariant residual.
\section{Lossless phase space and cubical Clifford root}
The two complex second-order channels have phase $(f_k,g_k,\dot f_k,\dot g_k)\in\C^4$. The proved readout has an inverse for nonzero mass and intertwines the continuum generator with first-order Dirac evolution. The direct certificate also shows uniqueness among candidates reproducing both original position coordinates and intertwining the specified continuum generator with the Dirac Hamiltonian.
Signed cubical incidence supplies $\beta$ and $\alpha_a$ satisfying
\[
 \beta^2=I,\quad\alpha_a^2=I,\quad
 \{\alpha_a,\alpha_b\}=2\delta_{ab}I,\quad\{\alpha_a,\beta\}=0.
\]
The proved basis change yields
\[
 H_D=m\beta+c_{19}\sum_a\alpha_a k_a,\quad
 H_D^2=(m^2+12|k|^2)I.
\]
This acts on the continuum tangent readout rather than exactly factoring the global finite-lattice linear spatial symbol. Define $\gamma^0=\beta$, $\gamma^a=\beta\alpha_a$ with Minkowski Clifford metric $\operatorname{diag}(1,-1,-1,-1)$. The checked finite continuum superpositions obey
\[
 (\ii\gamma^0\partial_t+\ii c_{19}\gamma^a\partial_a-m)\psi=0.
\]
The mapped spatial defect remains for the exact native generator. The complex eight-coordinate cubical root has a commuting flavor involution giving projectors $(I\pm F)/2$ onto two exhaustive rank-four invariant sectors of zero intersection, each carrying the free Dirac operator. The sectors are not identified with electron and positron or physical species.
\section{Centered evolution, density and current}
For $d=\Delta t$ the exact scalar lattice recurrence obeys
\[
 f_k^{j+1}-2f_k^j+f_k^{j-1}=-d^2E_k^2 f_k^j,\quad
 4d^{-2}\sin^2(\Omega_d d/2)=E_k^2.
\]
The low real phase branch has $0\leq d^2E_k^2\leq4$. Strict interior conditions give the oscillatory stability region; endpoint degeneracies are not coercive stability for arbitrary initial data. Two-layer velocity reconstruction, same-readout centered defect and modified-energy invariants remain in the chain. As $d\to0$ the admitted low phase frequency tends to $E_k$, not the exact continuum spatial symbol.
The Dirac density and current are $\rho_D=\psi^\dagger\psi$ and $j_D^a=c_{19}\psi^\dagger\alpha_a\psi$. For a single positive-frequency mode the normalized readout identifies positive native phase charge and Dirac density, and compares the literal C19 bond flux to the Dirac current with a vanishing long-wave remainder. In multi-momentum packets, pointwise interference terms differ; spatially integrated finite-periodic identities use character orthogonality to cancel mixed terms. See \path{normalized_density_is_positive_native_u1}, \path{periodic_integrated_positive_packet_charge_bridge}, and \path{periodic_integrated_positive_packet_current_bridge}. Mixed signed-frequency data are not generally a positive particle probability density. No measured charge or Born detection theorem follows.

\section{Representation-level spin and covariant free observables}
The expanded chain includes the cubical Lorentz algebra, generated transformations, spin-one-half spectrum and double-cover sign. The algebra applies to the derived free representation; exact ordinary Lorentz symmetry of raw finite-spacing dynamics is not claimed.
Number eight real corner amplitudes by $(x,y,z)\in\{0,1\}^3$. Define
\[
 (Kf)(x,y,z)=(-1)^z f(x,1-y,1-z).
\]
Lean verifies $K^2=-I$ and commutation with parity and the three signed transport flips. For cyclic oriented products $P_0=\Gamma_1\Gamma_2$, $P_1=\Gamma_2\Gamma_0$, $P_2=\Gamma_0\Gamma_1$, put $T_j=-sP_j$. Because $[T_0,T_1]=-2s^2P_2$, requiring $[T_0,T_1]=T_2$ and nonzero $s$ uniquely sets $s=1/2$ and $T_j^2=-I/4$. The proved real-to-complex map in the negative-flavor frame,
\[
 \Phi f=(f_0-\ii f_3,\,f_5+\ii f_6,\,f_4-\ii f_7,\,-f_1-\ii f_2),
\]
has a checked inverse, takes $K$ to multiplication by $\ii$ and intertwines the native-oriented real Hamiltonian with the standard four-component free Hamiltonian. It transports derivatives at a given time in both directions, not nonlinear physical rotations. See \path{realCube_spin_half} and \path{realCube_dirac_trajectory_iff}.
The downstream proof also includes covariant transformed spinors, bilinears, helicity, Gordon identities, spectral projectors, propagator residues, and a sixteen-channel Clifford/Fierz completeness identity with its finite-count normalization. The inherited Pauli--Lubanski square acts as $-3m^2/4$ on the stated mass shell. These are algebraic or continuum-free readout statements, not additional native interacting equations. The card identifies \path{lorentz_spin_half_from_native_action}, \path{complete_covariant_observables}, \path{covariant_observable_fierz_completeness}, and \path{covariant_observable_on_shell_pauli_lubanski_spin_half}.
\section{Quaternionic commutant and compatible complex structures}
Besides $K$, let $A$ be the signed $xy$ flip (sign from the output $y$ bit). Both commute with parity and all signed transport operators; $A^2=K^2=-I$ and $AK=-KA$. Every real-linear map commuting with the full free Hamiltonian family (independently varying mass and momentum) has a unique form
\[
 F=aI+bA+cK+dAK,\qquad a,b,c,d\in\R.
\]
Composition is quaternion multiplication. The proof isolates each generator, then propagates the image of the first corner impulse through the signed flips. Parity permits precisely four real coordinates; all commuting maps arise this way.
A compatible complex structure is a commuting map squaring to $-I$. The vector part of its square is $2a(b,c,d)$. A real scalar cannot square to $-1$, so $a=0$; the scalar part enforces $b^2+c^2+d^2=1$. The structures form the sphere of purely imaginary unit quaternions. Every real cube has unique quaternion coefficients on its two corner generators; the sum of squared lengths is the native eight-coordinate Euclidean norm. For each fixed compatible unit $J$ a constant orthogonal frame intertwines $J$ with $K$ for the whole free Hamiltonian family, transporting derivative equations in both directions. A time-dependent frame introduces extra derivative terms outside this proof. No point of the sphere is invariant under all frame symmetries; specifying the oriented matrix entry selects $K$ as extra data. The declarations \path{cube_commutant_classification}, \path{cube_complex_sphere}, \path{cube_two_generators}, \path{cube_sphere_trajectory}, \path{cube_no_preferred_unit}, and \path{cube_oriented_entry} express this classification. It does not select physical orientation or derive local gauge interaction.
\section{New spectral error and convergence theorem}
The earlier edition treated finite sums and integrated charge/current identities. The new continuous-time positive-frequency result treats summably dominated families. Define
\[
 E(k)=\sqrt{361+K_{19}(k)},\quad E_*(k)=\sqrt{361+12|k|^2}.
\]
Both are at least 19; since $(E-E_*)(E+E_*)=R_{\rm space}(k)$,
\[
 |E-E_*|\leq40r^4/38,\qquad 0\leq r\leq1/2,\quad |k_a|\leq r.
\]
For coefficients $a,b$, common spatial phase $x$ and time $t$,
\[
 |ae^{\ii(x-Et)}-be^{\ii(x-E_*t)}|
 \leq |a-b|+|b||t|40r^4/38.
\]
This follows by adding and subtracting one phase term and using $|e^{\ii u}-e^{\ii v}|\leq|u-v|$.
Each fixed mode index enters a shrinking momentum band; no uniform band cutoff across all indices is required. Native and comparison amplitudes have a common summable envelope. Matching follows from fixed two-channel input coefficients and the normalized branch embedding. At bounded possibly varying observation times, dominated convergence controls the spectral sum difference for common even varying spatial phases. \path{positive_packet_convergence} verifies the native generator and actual comparison eigenstate, not imposed oscillators. This continuous-time result does not itself establish convergence for all square-integrable data, fixed nonzero physical momentum, centered finite time steps, or nonlinear backgrounds. The next section gives a separate finite-step comparison under an occupied-mode band restriction rather than extending the scope of this dominated-convergence theorem.

\section{Finite-step comparison on occupied periodic modes}
\label{sec:finite-step}
\textbf{Edition 3.1.0 extension.} A historical finite-packet route has been restored using the current unchanged action and strengthened through reviewed LeanPool PR~1825 and owner PR~102. It compares the native selected transverse modal branch with the continuum tangent branch at the same integer tick; it is not the continuous-time dominated-convergence result of the preceding section.

Let $d$ be the time step, $n\in\mathbb N$ the number of updates, and let $a_m,b_m\in\C$ be the prepared scalar amplitudes on a finite set of momentum labels $m$. For any finite spatial coefficient family $\phi_m(i)$, the formal packet definitions are
\begin{align}
 N_n(i)&=\sum_m \phi_m(i)a_m\,e^{-\ii nd\Omega_d(k_m)},\\
 T_n(i)&=\sum_m \phi_m(i)b_m\,e^{-\ii nd E_*(k_m)}.
\end{align}
Here $E(k)=\sqrt{361+K_{19}(k)}$ and $E_*(k)=\sqrt{361+12|k|^2}$. The native phase uses the actual formal \path{uniformVerletAngularFrequency} evaluated at rest parameter 19: for $d\ne0$ it is
\[
 \Omega_d(k)=\frac{2}{d}\arcsin\!\left(\frac{dE(k)}{2}\right),
 \qquad \Omega_0(k)=E(k).
\]
The algebraic comparison of the declared complex phases holds for real $d$. Interpreting the selected native phase as an oscillatory root of the centered recurrence requires the previously stated admitted phase condition; in particular $d>0$ and $0<d^2E(k)^2<4$ provide the strict oscillatory interior. The phase definition outside that regime does not imply stability or a physical solution.

\subsection{Exact occupied-mode inequality}
Choose $0\leq r\leq 1/2$. Require $|k_{m,j}|\leq r$ for each coordinate $j$ only when $a_m\ne0$ or $b_m\ne0$. Define
\begin{align}
 B_m={}&|a_m-b_m|\notag\\
 &+|b_m|\,n|d|\left(
    |\Omega_d(k_m)-E(k_m)|+\frac{40r^4}{38}\right).
\end{align}
Then the checked theorem \path{finite_packet_pointwise_error} proves, at every site and every integer tick,
\[
 |N_n(i)-T_n(i)|\leq \sum_m |\phi_m(i)|B_m .
\]
The first term measures initialization mismatch; the second separates the native centered-step temporal frequency defect from the spatial long-wave defect. Both coefficients vanish for an unoccupied label. Thus no band hypothesis is needed at an absent mode, even though the finite sum includes all labels. The original stronger all-label band hypothesis remains available as a compatibility lemma.

The actual periodic cubic specialization \path{periodic_packet_pointwise_error} takes the quantized additive characters on $(\mathbb Z/L\mathbb Z)^3$, with $L$ a positive integer. The same label supplies the native momentum and the spatial character, whose modulus equals one. Consequently
\[
 |N_n(i)-T_n(i)|\leq \sum_m B_m.
\]
This is an absolute comparison bound, not exact equality of all lattice and continuum frequencies. A large number of ticks can amplify the error term, and the result assumes nothing about the speed of convergence of general nonlinear or interacting states.

\subsection{Nonzero moving occupied witness}
The theorem \path{periodic_packet_moving_occupied_mode} constructs an actual mode on the 16-cubed periodic lattice: the momentum label is $(1,0,0)$, so that $k=(2\pi/16,0,0)$. Take $a=b=1$ at this label and zero at the other labels. The occupied support satisfies $|k_j|\leq1/2$, both amplitudes are nonzero at the selected label, and the tangent group-velocity component is strictly positive:
\[
 v_x=\frac{c_{19}^2 k_x}{E_*(k)}>0 .
\]
The witness is a discrete Fourier mode, not a localized traveling electron, and the velocity is a native dimensionless tangent readout rather than a physical measurement. A stable nonzero step may be chosen within the strict oscillatory band. This witness establishes that the occupied-mode premises are nonvacuous for a prepared mode with nonzero tangent velocity, not that motion of an arbitrary initial condition has been derived.

The related finite spatial frame reduction retains the established pairing. In the normalized frame, orthogonality gives
\[
 \sum_i\overline{\sum_m\phi_m(i)u_m}
             \left(\sum_m\phi_m(i)v_m\right)
     =\sum_m\overline{u_m}v_m .
\]
The owner repair reuses the existing pairing theorem after scaling by $\sqrt{|\mathrm{Site}|}$ to reconcile normalized and raw spatial sums, rather than reproving a competing normalization. \path{scalar_spatial_synthesis_inner} and \path{scalar_spatial_synthesis_parseval} express the finite frame identities. The scalar phase comparison and separate tangent spinor density/current identities do not identify pointwise physical probability or native arbitrary-packet current with a measured particle trajectory.

\subsection{Rest frequency versus spectral separation}
At rest, the existing free tangent has eigenvalues $+19$ and $-19$ in the declared units. The positive rest frequency is $m=19$, while the separation between these spectral branches is $2m=38$. The owner comment and phase-transport proof distinguish them explicitly: \path{transportClockRatio} divides the tangent transport phase rate by 19, not 38. The denominator 38 in the spatial error term above arises separately from the lower bound $E(k)+E_*(k)\geq38$. None of these dimensionless values identifies the physical electron mass or a measured clock scale.

\section{Independent Dirac adjoint and covariant solution transport}
\textbf{Edition 3.2.0 extension.} The previous native covariant-observable results are retained. The new Lean modules use the independently defined Weyl gamma matrices, Spin group and Lorentz action from Tau Ceti's \path{CliffordAlgebra.Dirac.Covariance}. In this section only, time-first spacetime coordinates and the differential residual use the library's natural-unit convention. No claim of an exactly Lorentz-covariant finite-grid evolution is made.

\subsection{Indefinite pairing and contracted current}
Write $S=S(s)$ for the independent Weyl matrix of a Spin element $s$, $\Lambda=\Lambda(s)$ for its real time-first Lorentz transformation, and $\gamma^0$ for the library time gamma. For complex four-component columns $u,v$, write
\[
 \bar u=u^\dagger\gamma^0,\qquad B(u,v)=\bar u v,\qquad
 P(u,v)=u^\dagger v.
\]
The identities $S^\dagger\gamma^0 S=\gamma^0$ and
$\overline{Su} S=\bar u$ imply $B(Su,Sv)=B(u,v)$. If
$\Gamma(x)$ denotes the library's Clifford vector matrix of the time-first real vector $x$, the contracted current is
$J(u,v;x)=\bar u\Gamma(x)v$. The checked statements are
\[
 J(Su,Sv;\Lambda x)=J(u,v;x),\qquad J(u,v;e_0)=P(u,v).
\]
The second identity uses $(\gamma^0)^2=I$. The contraction is invariant when both spinors \emph{and} the vector transform. It does not assert that the time component is a scalar invariant under boosts, or independently derive a conservation law for an interacting field.

The distinction is witnessed rather than inferred merely from notation. In the Weyl ordering, the first basis column $u=(1,0,0,0)^T$ has $P(u,u)=1$ and $B(u,u)=0$; the column $(1,0,-1,0)^T$ has $B(v,v)=-2$. The lift of the determinant-one diagonal matrix $\operatorname{diag}(2,1/2)$ sends the first column to twice itself, changing its positive pairing from 1 to 4. The same actual Spin element has the forward time--first-spatial block
\[
 \begin{pmatrix}17/8 & 15/8\\15/8 & 17/8\end{pmatrix}
\]
and fixes the other two coordinates. Its inverse sends $(3,1,2,0)$ to $(9/2,-7/2,2,0)$, an off-axis witness of the inverse-sign convention.

\subsection{Chirality and native readout normalization}
For the independent chirality involution $\Gamma_5$, define
$Q_\pm=(I\pm\Gamma_5)/2$. The checked Weyl block formulas are
$Q_+=\operatorname{diag}(I_2,0)$ and $Q_-=\operatorname{diag}(0,I_2)$.
The projectors are self-adjoint and idempotent, their products in both orders vanish, and their sum is the identity. Both commute with the actual Spin lift while the time gamma exchanges them:
\[
 Q_+\gamma^0=\gamma^0Q_-,\qquad Q_-\gamma^0=\gamma^0Q_+.
\]
These identities classify the chiral projections of the independent carrier. They do not choose a physical chirality or a particle species. In particular the chiral projections are not the earlier cubical flavor projections.

The bridge operates on the existing native four-coordinate readout, not on an independently posited spinor at each native lattice site. Let $W$ denote the previously established, invertible but unnormalised native-to-Weyl basis map. The Lean theorem \path{native_diracPairing} proves
\[
 B(Wu,Wv)=2 B_{\rm native}(u,v).
\]
The factor two is a normalization identity of this basis map, not a physical charge or probability calibration. This anchors the independent indefinite pairing to the earlier native spinor construction.

\subsection{Actual derivatives and solution transport}
For a spinor field $\psi$ on real time-first spacetime, define
\[
 \psi_s(x)=S\psi(\Lambda^{-1}x).
\]
Given an actual Fr\'echet derivative $D$ of $\psi$ at $y=\Lambda^{-1}x$, the chain-rule theorem gives the derivative at $x$ of the pulled-back field as $D_s=S\circ D\circ\Lambda^{-1}$. The independent gamma covariance then implies
\[
 \mathcal D(D)=\sum_{\mu=0}^3\gamma^\mu D(e_\mu),\qquad
 \mathcal D(D_s)=S\mathcal D(D).
\]
For real mass parameter $m$ and residual
$R_m(u,D)=\ii\mathcal D(D)-mu$, this yields
$R_m(Su,D_s)=S R_m(u,D)$. Thus differentiability at $y$ and zero free residual there imply zero free residual of the transported field at $x$. The theorem uses actual Fr\'echet derivatives, not a formal substitution of symbolic partial derivatives. Pointwise validity yields a transported free solution wherever the hypotheses hold; global differentiability, interacting evolution and finite-grid covariance are not conclusions of this theorem. These are formalizations of standard continuum Dirac mathematics; the contribution here is the machine-checked independent-carrier extension and exact connection to the native readout.

\section{Global obstructions and physical limits}
The exact global native squared transport is a nonnegative local bond sum. This does not make the continuum-oriented Clifford transport an exact local square root on the entire Brillouin zone. \path{free_fermion_no_global_exact_local_oriented_root} rules out the specified odd periodic factorization by an axial Brillouin-zone boundary witness. Odd periodic coefficients vanish there whereas exact native transport is nonzero. This is not a no-go theorem for all possible lattice operators. A dimensionless mass 19 does not choose a physical energy-conversion factor (\path{free_fermion_absolute_energy_scale_not_selected}).
No nonlinear localized electron, physical flavor selection, electromagnetic interaction, charge calibration, magnetic moment, spin-statistics, general fixed-physical-scale finite-time Dirac convergence or experimental validation is established here. Other C19 cards report gauge, optical, and measurement constructions separately with their own limitations; they are not incorporated into the free Dirac claim.
\section{Formal verification and version record}
The version 3.0.0 \href{https://github.com/LeanPool/lean-pool/blob/main/LeanPool/projects/lattice-dirac-derivation.yaml}{LeanPool project card} identified standalone source at
\href{https://github.com/gpartin/LeanDiracDerivation/tree/3dea633b9ffa47e35a7635211b951ea493977ada}{3dea633b9ffa}. Version 3.0.0 cited the later owner commit
\href{https://github.com/gpartin/LeanDiracDerivation/tree/6a6afda36147dd5a787dc027943e82d88efec9c5}{6a6afda36147}, whose full Lean proof workflow passed. Accepted \href{https://github.com/LeanPool/lean-pool/pull/1371}{PR 1371} provides quaternion classification; \href{https://github.com/LeanPool/lean-pool/pull/1396}{PR 1396} preserves reviewed adaptations; \href{https://github.com/LeanPool/lean-pool/pull/1443}{PR 1443} adds spectral and readout results. Version 2.0.0 used \path{e009e580f51e25c8d6184d74d5ea9a520000cf74}. The active import is:
\begin{verbatim}
import LeanDirac
#check LeanDirac.complete_dirac_derivation
#check LeanDirac.substrate_action_mode_to_free_dirac
\end{verbatim}
\clearpage
\begin{longtable}{p{.32\linewidth}p{.58\linewidth}}
\toprule
Stage & Declaration or certificate (namespace LeanDirac)\\\midrule
\endhead
Action & \path{substrate_action}, \path{substrate_action_variation}\\
Normalization & \path{kinetic_metric_classification}, \path{equal_inherited_metric_forces_B_one}\\
Hessian & \path{substrate_transverse_action_compatibility}, \path{periodic_modal_action_hessian}\\
Readout and root & \path{substrate_action_mode_to_free_dirac}, \path{cubical_flavor_classification}\\
Free equation & \path{complete_dirac_derivation}, \path{lorentz_spin_half_from_native_action}\\
Observables & \path{complete_covariant_observables}, \path{covariant_observable_fierz_completeness}\\
Real representation & \path{realCube_dirac_trajectory_iff}, \path{realCube_spin_half}\\
Commutant & \path{cube_commutant_classification}, \path{cube_complex_sphere}\\
Packet limit & \path{positive_packet_convergence}\\
Obstructions & \path{free_fermion_no_global_exact_local_oriented_root}, \path{free_fermion_absolute_energy_scale_not_selected}\\
\bottomrule
\end{longtable}
To reproduce the historical version 3.0.0 owner snapshot:
\begin{verbatim}
git clone https://github.com/gpartin/LeanDiracDerivation.git
cd LeanDiracDerivation
git checkout 6a6afda36147dd5a787dc027943e82d88efec9c5
python scripts/verify_release.py
lake build FieldBridge
lake env lean FieldBridgeAudit.lean
\end{verbatim}
The verifier builds production facade and audit, rejects unfinished proofs and forbidden declarations, and checks compiled axiom dependencies against the standard allowance \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}. Lean 4.36.0 and dependencies are pinned in that historical manifest.

\subsection{Edition 3.1.0 verified source}
The new finite-step section is checked at exact owner source \href{https://github.com/gpartin/LeanDiracDerivation/tree/49e97c28ed121359bfa89af73fa08d9b95c75902}{49e97c28ed12}, merged through \href{https://github.com/gpartin/LeanDiracDerivation/pull/102}{owner PR 102}. Both the exact main \href{https://github.com/gpartin/LeanDiracDerivation/actions/runs/53309830242}{Lean proof} and \href{https://github.com/gpartin/LeanDiracDerivation/actions/runs/53309830608}{proof discovery} workflows passed. The corresponding reviewed downstream project is \href{https://github.com/LeanPool/lean-pool/pull/1825}{LeanPool PR 1825}, immutable merge \href{https://github.com/LeanPool/lean-pool/tree/174604ded865ba82bccac6dccf348b375d045255/LeanPool/LatticeDiracDerivation}{174604ded865}; see its \href{https://github.com/LeanPool/lean-pool/blob/174604ded865ba82bccac6dccf348b375d045255/LeanPool/projects/lattice-dirac-derivation.yaml}{accepted card}. This section is a scoped addition, not a claim that every declaration modified in the broad cleanup is a new mathematical result. Historical mathematical content is credited as a recovery; the occupied-mode repair and independent finite-frame pairing reuse are the reviewed refinements.

The newer owner snapshot pins Lean 4.37.0 with the following key dependencies (all other pins remain in the exact committed manifest):
\begin{quote}\small
C19Core: \path{0604380407f4bf6806e378802ae226bcc0826383}\\
Mathlib: \path{b19a33db3379b26e9dd8e640ee93c4f0548fca0a}\\
TauCeti: \path{8da081f38942c3b2b4930ac863f772106d6ef9d8}
\end{quote}
To reproduce this edition:
\begin{verbatim}
git clone https://github.com/gpartin/LeanDiracDerivation.git
cd LeanDiracDerivation
git checkout 49e97c28ed121359bfa89af73fa08d9b95c75902
python scripts/verify_release.py
\end{verbatim}
The verifier builds the production facade and environment audit, runs \path{LeanDiracAudit.lean}, checks standard axiom dependencies, and verifies source hygiene. The new theorem file is \href{https://github.com/gpartin/LeanDiracDerivation/blob/49e97c28ed121359bfa89af73fa08d9b95c75902/LeanDirac/FiniteStepPacketRecovery.lean}{FiniteStepPacketRecovery.lean}; the rest-frequency distinction is recorded in \href{https://github.com/gpartin/LeanDiracDerivation/blob/49e97c28ed121359bfa89af73fa08d9b95c75902/LeanDirac/PhaseHarmonyAndVelocityVariance.lean}{PhaseHarmonyAndVelocityVariance.lean}. In an imported Lean file the full theorem names are:
\begin{quote}\small
\path{LeanDirac.FiniteStepPacketRecovery.finite_packet_pointwise_error}\\
\path{LeanDirac.FiniteStepPacketRecovery.periodic_packet_pointwise_error}\\
\path{LeanDirac.FiniteStepPacketRecovery.periodic_packet_moving_occupied_mode}
\end{quote}
This manuscript reports the cited successful hosted verification, not a newly run proof build. Owner Lean source remains MIT, with downstream LeanPool attribution and its separate Apache license retained; manuscript license is CC BY 4.0.
\subsection{Edition 3.2.0 verified source}
The extension was accepted through \href{https://github.com/LeanPool/lean-pool/pull/1860}{LeanPool PR 1860}, immutable merge \href{https://github.com/LeanPool/lean-pool/tree/40c6e5ad6c8c379b4de892cbd0d8431004352cd9/LeanPool/LatticeDiracDerivation}{40c6e5ad6c8c}, and \href{https://github.com/LeanPool/lean-pool/blob/40c6e5ad6c8c379b4de892cbd0d8431004352cd9/LeanPool/projects/lattice-dirac-derivation.yaml}{accepted project card}, which registers sixteen additional Dirac declarations. The corresponding owner proof entered through \href{https://github.com/gpartin/LeanDiracDerivation/pull/104}{PR 104} at \href{https://github.com/gpartin/LeanDiracDerivation/tree/62941549f222f4049ac03baef02d7886aec97e32}{62941549f222}; review wording was backported without changing the proof through \href{https://github.com/gpartin/LeanDiracDerivation/pull/105}{PR 105}, exact current owner \href{https://github.com/gpartin/LeanDiracDerivation/tree/2a406513c290e6ce83fcce63166108200585fea6}{2a406513c290}. Exact main \href{https://github.com/gpartin/LeanDiracDerivation/actions/runs/53464607274}{Lean proof} and \href{https://github.com/gpartin/LeanDiracDerivation/actions/runs/53464607584}{proof discovery} passed. The action, existing Dirac proofs, Lean 4.37.0 and dependency lock are unchanged by the extension.

The production modules are \href{https://github.com/gpartin/LeanDiracDerivation/blob/2a406513c290e6ce83fcce63166108200585fea6/LeanDirac/TauCetiDiracAdjointTransport.lean}{TauCetiDiracAdjointTransport.lean} and \href{https://github.com/gpartin/LeanDiracDerivation/blob/2a406513c290e6ce83fcce63166108200585fea6/LeanDirac/TauCetiDiracAdjointNativeBridge.lean}{TauCetiDiracAdjointNativeBridge.lean}.
\begin{longtable}{p{.28\linewidth}p{.62\linewidth}}
\toprule
Result & Declaration (namespace \path{LeanDirac.TauCetiDiracAdjointTransport})\\\midrule
\endhead
Invariant pairing & \path{diracPairing_spin}\\
Contracted current & \path{diracCurrentContract_spin}, \path{diracCurrentContract_time}\\
Explicit controls & \path{negativePairingColumn_value}, \path{positivePairing_not_spin_invariant}, \path{axialBoostWitness_off_axis_inverse}\\
Chiral projectors & \path{chiralPlus_idempotent}, \path{chiralMinus_idempotent}, \path{chiralPlus_mul_chiralMinus}, \path{chiralPlus_add_chiralMinus}\\
Spin and parity & \path{chiralPlus_spin}, \path{chiralMinus_spin}, \path{chiralPlus_parity}\\
Derivative transport & \path{spinPullback_hasFDerivAt}\\
Free solution & \path{spinPullback_solution}\\
Native pairing & \path{native_diracPairing}\\
\bottomrule
\end{longtable}
To reproduce this edition:
\begin{verbatim}
git clone https://github.com/gpartin/LeanDiracDerivation.git
cd LeanDiracDerivation
git checkout 2a406513c290e6ce83fcce63166108200585fea6
python scripts/verify_release.py
lake build FieldBridge
lake env lean FieldBridgeAudit.lean
\end{verbatim}
This manuscript reports the cited successful hosted verification and does not claim a new proof build. The dependency and source provenance remain pinned, including the Tau Ceti Clifford and Spin data used in these new modules. LeanPool acceptance is formal library integration, not conventional physics peer review or empirical validation.
\subsection{Edition 3.0.0 changelog}
\begin{itemize}
\item Replaces the historical declared kinetic normalization and quartic production action with the current action, conditional equal-metric classification, and restricted compatibility theorem.
\item Retains the free Dirac, finite spacing, time and density/current scope, including both cubical rank-four copies.
\item Adds real-coordinate spin, quaternion commutant, compatible complex structures and scoped covariant observables.
\item Adds summable positive-frequency spectral convergence and oriented-root and absolute-unit obstructions.
\item Updates source pins and scope; the prior archive and its license remain unchanged.
\end{itemize}
\subsection{Edition 3.1.0 changelog}
\begin{itemize}
\item Keeps the original reciprocal action, literal native rest frequency, and all earlier conditional free Dirac results.
\item Restores the finite-step scalar/modal packet result on actual native phases, with the reviewed occupied-support error bound and a nonzero moving 16-cubed periodic witness.
\item Retains old all-label compatibility statements and reuses the independently checked finite-frame pairing with explicit normalization.
\item Clarifies the distinction between positive rest frequency 19 and rest branch separation 38; adds immutable reviewed source and verification references.
\item Preserves the earlier version 3.0.0 DOI, proof pins, and rights, and does not claim a physical localized electron or general interacting or fixed-physical-scale convergence.
\end{itemize}
\subsection{Edition 3.2.0 changelog}
\begin{itemize}
\item Preserves the version 3.1.0 action, occupied-mode error bound, moving witness, historical proof record and limits.
\item Adds the independent Weyl-carrier Dirac adjoint, invariant scalar pairing, contracted-current covariance and concrete boost/indefiniteness controls.
\item Adds the complementary chiral projection identities, actual Fr\'echet derivative transport, pointwise free solution transport under explicit hypotheses, and exact factor-two native pairing normalization.
\item Records accepted LeanPool PR 1860 and owner proof and review snapshots. Previous editions and rights are unchanged.
\end{itemize}
G. D. Partin directed the mathematical program and reviewed the results. AI agents assisted Lean implementation, proof exploration, refactoring, verification and manuscript preparation. The LeanPool card records provenance. Independent scrutiny is welcome.
\section{Related work and conclusion}
The Dirac--Kahler and lattice-fermion literature established connections between incidence, differential forms and Clifford structure; lattice species multiplicity and locality are classical subjects. The two-copy classification does not claim to evade general lattice no-go theorems. The contribution is the explicit machine-checked route from one reciprocal lattice action to its selected free Dirac tangent, together with conditional normalization, representation classification, bounded errors and obstructions. The finite-step occupied-mode estimate and explicit nonzero moving mode add a further prepared mathematical checkpoint without extending that result to interacting states. The independent Weyl-carrier adjoint, current, chirality and differential transport add a second link to standard continuum mathematics, including the exact native pairing normalization, while retaining the explicit free-equation and differentiability assumptions. It supplies a mathematical starting point for separate nonlinear and observational tests, not their physical completion.
\paragraph{LeanPool acknowledgment and contributor provenance.} The author thanks the LeanPool maintainers and reviewers for formal-source review, integration and reproducibility checks. Formal verification concerns the mathematical statements under their stated hypotheses; it does not constitute journal peer review, experimental validation or endorsement of the physical model. We specifically credit the documented review revisions by Vasily Ilin (GitHub: Vilin97): reuse of shared Fierz and C19 moment proofs and retention of licensed general lattice Dirac results in PR 1191, and shared centered-update and infinite-lattice dynamics in PR 1497. This is separate from the independent library providers and the original owner proof pins. The present credit correction does not assert that all reviewer implementations were present in the first standalone source. Documented accepted review history: \href{https://github.com/LeanPool/lean-pool/pull/1191}{PR 1191} (2026-12-06 UTC, \href{https://github.com/LeanPool/lean-pool/commit/3a8cdcad7cdadb321d98a39c0dbf0002fc4392b1}{3a8cdcad}); \href{https://github.com/LeanPool/lean-pool/pull/1497}{PR 1497} (2026-12-22 UTC, \href{https://github.com/LeanPool/lean-pool/commit/36004c138aac2ba2ff3e1aa886bcaca535280149}{36004c13}); \href{https://github.com/LeanPool/lean-pool/pull/1135}{PR 1135} (2026-12-02 UTC, \href{https://github.com/LeanPool/lean-pool/commit/1f8afaffe11ba6c5b66ebcb75708fdcce1d77f66}{1f8afaff}); \href{https://github.com/LeanPool/lean-pool/pull/1390}{PR 1390} (2026-12-21 UTC, \href{https://github.com/LeanPool/lean-pool/commit/d64fecc34180d7ff014e5d31feef253313b0f698}{d64fecc3}); \href{https://github.com/LeanPool/lean-pool/pull/1825}{PR 1825} (2027-01-02 UTC, \href{https://github.com/LeanPool/lean-pool/commit/174604ded865ba82bccac6dccf348b375d045255}{174604de}); \href{https://github.com/LeanPool/lean-pool/pull/1860}{PR 1860} (2027-01-03 UTC, \href{https://github.com/LeanPool/lean-pool/commit/40c6e5ad6c8c379b4de892cbd0d8431004352cd9}{40c6e5ad}). Documented reviewer source: \href{https://github.com/LeanPool/lean-pool/commit/cf9d694110a8670b3e7adf39a11fe042cc66d5c9}{cf9d6941}, \href{https://github.com/LeanPool/lean-pool/commit/3663fa70ad632ccf4fa58871a866467d1efc1763}{3663fa70}, \href{https://github.com/LeanPool/lean-pool/commit/6385d4ea79190aa2081d2a18605a2c080c5b2743}{6385d4ea}. This attribution-only edition changes neither the mathematical statements nor the earlier manuscript proof pins.


\begin{thebibliography}{9}
\bibitem{dirac} P. A. M. Dirac, The quantum theory of the electron, Proc. R. Soc. Lond. A 117, 610--624 (1928). \href{https://doi.org/10.1098/rspa.1928.0023}{doi:10.1098/rspa.1928.0023}.
\bibitem{nn} H. B. Nielsen and M. Ninomiya, A no-go theorem for regularizing chiral fermions, Phys. Lett. B 105, 219--223 (1981). \href{https://doi.org/10.1016/0370-2693(81)91026-1}{doi:10.1016/0370-2693(81)91026-1}.
\bibitem{bj} P. Becher and H. Joos, The Dirac--Kahler equation and fermions on the lattice, Z. Phys. C 15, 343--365 (1982). \href{https://doi.org/10.1007/BF01614426}{doi:10.1007/BF01614426}.
\bibitem{rabin} J. M. Rabin, Homology theory of lattice fermion doubling, Nuclear Phys. B 201, 315--332 (1982). \href{https://doi.org/10.1016/0550-3213(82)90434-5}{doi:10.1016/0550-3213(82)90434-5}.
\bibitem{teixeira} F. L. Teixeira, Differential forms in lattice field theories: An overview, ISRN 487270 (2013). \href{https://doi.org/10.1155/2013/487270}{doi:10.1155/2013/487270}.
\bibitem{lean} L. de Moura and S. Ullrich, The Lean 4 theorem prover and programming language, CADE 28, 625--635 (2021). \href{https://doi.org/10.1007/978-3-030-79876-5_37}{doi:10.1007/978-3-030-79876-5\_37}.
\bibitem{mathlib} The mathlib Community, The Lean mathematical library, CPP (2020), 367--381. \href{https://doi.org/10.1145/3372885.3373824}{doi:10.1145/3372885.3373824}.
\bibitem{old} G. D. Partin, A Lean Verified Derivation of the Free Linearized Dirac Equation from a Two Field C19 Lattice Action, v2.0.0 (2026), \href{https://doi.org/10.5281/zenodo.24444104}{doi:10.5281/zenodo.24444104}.
\bibitem{v3} G. D. Partin, A Lean Verified Derivation of the Free Linearized Dirac Equation from a Two Field C19 Lattice Action, v3.0.0 (2026), \href{https://doi.org/10.5281/zenodo.25644359}{doi:10.5281/zenodo.25644359}.
\bibitem{v31} G. D. Partin, A Lean Verified Derivation of the Free Linearized Dirac Equation from a Two Field C19 Lattice Action, v3.1.0 (2027), \href{https://doi.org/10.5281/zenodo.25904863}{doi:10.5281/zenodo.25904863}.
\end{thebibliography}
\end{document}